\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsfonts,amssymb,amsthm,booktabs,graphicx,microtype}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor,tikz}
\usepackage{hyperref}
\definecolor{navy}{HTML}{142F4D}
\definecolor{teal}{HTML}{00695F}
\definecolor{slate}{HTML}{395973}
\definecolor{ice}{HTML}{E9F5F3}
\definecolor{rose}{HTML}{AE4B38}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Degree and monomial lower bounds for refuting threshold network fits},
pdfauthor={Xidan Song and Ruifeng Cao},
pdfsubject={Werby's Question 6.1 on proof complexity of threshold networks. DOI 10.5281/zenodo.25323874},
pdfkeywords={sum of squares, proof complexity, threshold networks, Positivstellensatz}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\TR}{\mathrm{TR}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\step}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\title{Degree and monomial lower bounds for refuting threshold network fits}
\author{Xidan Song \and Ruifeng Cao}
\date{17 December 2026}
\newcommand{\archiveurl}{https://doi.org/10.5281/zenodo.25323874}
\newcommand{\archivedoi}{\href{\archiveurl}{10.5281/zenodo.25323874}}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\color{teal}PREPRINT\quad 17 DECEMBER 2026\hfill DOI\quad\archivedoi}\par
\vspace{4pt}\noindent{\color{teal}\rule{\linewidth}{0.7pt}}\par
\vspace{12pt}\noindent{\LARGE\bfseries\color{navy}Degree and monomial lower bounds for\\[3pt]refuting threshold network fits\par}
\vspace{13pt}
\noindent
\begin{minipage}[t]{.475\linewidth}
\raggedright\small
{\large\bfseries\color{navy}Xidan Song}\par
\vspace{3pt}
School of Computer Science\\
Wuhan University\par
\vspace{3pt}
\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}\\
{\footnotesize\sffamily ORCID\enspace\href{https://orcid.org/0000-0003-2612-6296}{0000-0003-2612-6296}}
\end{minipage}\hfill
\begin{minipage}[t]{.485\linewidth}
\raggedright\small
{\large\bfseries\color{navy}Ruifeng Cao}\par
\vspace{3pt}
School of Engineering\\
The University of Manchester\par
\vspace{3pt}
\href{mailto:ruifeng.cao@manchester.ac.uk}{\texttt{ruifeng.cao@manchester.ac.uk}}\\
{\footnotesize\sffamily ORCID\enspace\href{https://orcid.org/0000-0001-9077-9561}{0000-0001-9077-9561}}
\end{minipage}\par
\vspace{5pt}
\begin{abstract}
\noindent
We answer the three parts of Werby's Question~6.1 for the unit-margin encoding of two-layer threshold networks. For every fixed number $s\ge 2$ of hidden units, the degree required to certify infeasibility is unbounded. At width two, we construct samples of $N$ Boolean points of Hamming weight four for which the minimum refutation degree is $\Theta(N)$ and the minimum monomial count is $2^{\Theta(N)}$, both for static sums of squares and for static Positivstellensatz proofs. We count only the monomials in the polynomials being squared, even when products of inequalities have unrestricted length. The construction replaces each edge bit of a parity instance by two bits whose sum modulo two recovers the original bit. A separate argument proves a degree lower bound of $2s+2$ for every nonempty finite sample in convex position, even with products of inequalities. We formalize the proofs in Lean~4 over real polynomial rings.
\end{abstract}
\section{The questions}
A sample may require a long proof of infeasibility even when the network has only two hidden units. Blum and Rivest \cite{BR} proved that training such a network is NP-complete. This leaves open the quantitative cost of certifying failure in a specified algebraic proof system. Werby \cite{Werby} gave a degree lower bound of $2s+2$ for static sums of squares (SOS) on samples in convex position and an upper bound of $2sN+2$ whenever the system is infeasible. Question~6.1 asks for an upper bound depending linearly on $s$ alone, a lower bound on proof size, and a degree lower bound when products of inequalities are allowed.

\step{Model}
Let $\varnothing\ne S\subset\R^D$ be finite, $N=|S|$, $f:S\to\{0,1\}$ and $\epsilon_x=2f(x)-1$. Write $s\ge1$ for the number of hidden units. In $\TR(f,S,s)$ the hidden outputs $y_{i,x}$ obey $y_{i,x}^2-y_{i,x}=0$. All weights and thresholds are real. Following \cite{Werby}, impose
\begin{align}
 B_{i,x}&=(2y_{i,x}-1)(w_i\cdot x-\theta_i)-1\ \ge0,\label{eq:bot}\\
 T_x&=\epsilon_x\left(\sum_{i=1}^s v_i y_{i,x}-\theta\right)-1\ \ge0.\label{eq:top}
\end{align}
Finite strict separation can be rescaled to these unit margins. All Boolean samples are in convex position, since every vertex of a cube is exposed.

Write $A_j$ for the left sides of \eqref{eq:bot} and \eqref{eq:top}. A static Positivstellensatz (PS) refutation is a finite polynomial identity
\begin{equation}\label{eq:ps}
 -1=\sum_\alpha P_\alpha^2\prod_{j\in J_\alpha} A_j
       +\sum_{i,x}Q_{i,x}(y_{i,x}^2-y_{i,x}).
\end{equation}
Lists $J_\alpha$ may be empty and may repeat factors. Static SOS requires $|J_\alpha|\le1$. Discard zero roots. Our degree and size measures are
\[
 D_{\rm ref}=\max_\alpha(2\deg P_\alpha+2|J_\alpha|),\qquad
 M=\sum_\alpha|\operatorname{supp}P_\alpha|.
\]
Here support means the nonzero monomials of the expanded polynomial in the original variables. Occurrences in different squares count separately. Neither measure charges the $Q_{i,x}$, and $M$ does not charge the products. We make no claim about roots given by arithmetic circuits.

\begin{theorem}[Two hidden units]\label{thm:main}
Let $C=75\,497\,472$, $v\ge C$ an integer and $k=\lfloor v/C\rfloor$. There are $N=22v+10$ distinct Boolean points of weight four in dimension $12v+16$ with a labelling infeasible at width two. Every static PS refutation satisfies
\[
 D_{\rm ref}>k,\qquad M\ge 2^{k-1}.
\]
The sample possesses an SOS refutation of degree at most $4N+2$ and size at most $3N\cdot 3^{2N}$.
\end{theorem}
\begin{theorem}[Arbitrary widths]\label{thm:width}
For every $s\ge2$ and integer $B\ge0$ there is an infeasible sample in convex position with $B<N\le9\cdot10^9s(B+1)$. Every static PS refutation has degree greater than $B$. If each product has length at most $B+1$, then $M\ge2^B$. In particular this holds for static SOS.
\end{theorem}
\begin{theorem}[All samples in convex position]\label{thm:universal}
On every finite nonempty sample in convex position and for every labelling, any static PS refutation has degree at least $2s+2$.
\end{theorem}

Theorem~\ref{thm:width} rules out every bound depending only on width, even with finitely many widths excluded. The size statement concerns expanded roots as in the monomial measures of proof complexity \cite{AH}. Theorem~\ref{thm:main} allows a product of any length at zero cost in $M$. For wider networks the product length restriction applies only to the size conclusion.

\section{Degree conventions and existence of certificates}
For positive width each inequality has degree exactly two. The hidden bias gives a quadratic term with its bit, and the top score contains a nonzero bilinear term. As the ring is a domain, each nonzero summand has the charged degree. Grouping equal products into a single SOS multiplier gives the same degree bound. In a degree-compatible monomial order every nonzero square has positive leading coefficient, so the largest leading monomial in a sum of squares survives. Multiplication by a fixed nonzero product adds its degree. This also covers coefficients combined before taking the total degree.

\begin{lemma}\label{lem:upper}
An infeasible width-$s$ instance on $N$ points has an SOS refutation with degree at most $2sN+2$ including the equation terms, and $M\le(s+1)N3^{sN}$. Conversely, any PS refutation implies infeasibility.
\end{lemma}
\begin{proof}
We track supports in the indicator construction of \cite[Proposition 2.4]{Werby}. Fix a Boolean assignment $a$ to the $sN$ hidden bits. The inequalities reduce to $r_j\cdot z\ge1$ on the remaining variables. The origin belongs to the convex hull of the row normals, since strict separation followed by scaling would give a solution. Thus nonnegative numbers $c_{a,j}$ summing to one give $\sum_j c_{a,j} A_j(a,z)=-1$. For each $a$ let
\[
 I_a(y)=\prod_{a_i=1}y_i\prod_{a_i=0}(1-y_i).
\]
Modulo the idempotence equations, $I_a^2=I_a$, $I_a y_i=a_i I_a$ and $\sum_a I_a=1$. Thus taking the roots $\sqrt{c_{a,j}}I_a$ for the factors $A_j$ gives the identity modulo those equations. A root has at most $2^{\#\{i:a_i=0\}}$ monomials. Summing over assignments and then over $(s+1)N$ rows gives the claim.

To restore the equation terms, reduce each monomial of the residual polynomial by $y_i^e\mapsto y_i^{e-1}$ for $e\ge2$. Each difference is a multiple of $y_i^2-y_i$ of at most the initial degree. The linear map truncating every positive bit exponent to one annihilates the Boolean ideal, so the final remainder is zero. This works for any degree budget and preserves the square list. The converse follows by evaluation at a feasible point.
\end{proof}

\section{From parity equations to Boolean samples}\label{sec:encoding}
Let $\Phi$ have $n$ Boolean variables $z_i$ and $m$ parity equations $C$ on triples of distinct variables. Assume the underlying triples are distinct. Use a hypergraph with vertices $a,i^+,i^-$ for all $i$, where $a$ is a single common anchor. Insert every pair $\{i^+,i^-\}$. For each of the four assignments $b$ violating a given equation on $(i_1,i_2,i_3)$, insert a four-edge consisting of $a$ and the three literal vertices with colours $z_{i_j}\oplus b_j$. Here the colours of $a,i^+,i^-$ are respectively $0,z_i,1-z_i$.

Any two-colouring without monochromatic edges can be put in this form by swapping colours to make $a$ zero and using the pair edges. A four-edge is monochromatic precisely when its triple equals the forbidden assignment. Thus proper two-colourings exist exactly when $\Phi$ is satisfiable.

\step{The sample $S_0$}
Give each vertex a private block of four coordinates and use three more blocks $b_1,b_2,b_3$. Write $q_u$ for the indicator of block $u$. The points $q_u$ for hypergraph vertices have label zero. For an edge $E$ of size $h\in\{2,4\}$, divide each participating block into $h$ consecutive pieces of equal size. The $h$ positive points $p_{E,j}$ each take piece $j$ from every participating block. This gives
\begin{equation}\label{eq:centroid}
 \sum_{u\in E}q_u=\sum_{j=1}^{h}p_{E,j}.
\end{equation}
On the three auxiliary blocks use the triangle with all labels reversed. The $q_{b_i}$ are positive and the two half-block points for each pair are negative. Block supports and the chosen pieces distinguish all points. Each has weight four and
\begin{equation}\label{eq:counts}
 D=8n+16,\qquad N_0=(2n+1)+2n+16m+3+6=4n+16m+10 .
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.54cm,y=0.54cm,font=\small]
\foreach \shift/\side in {0/0,10/1}{
 \begin{scope}[shift={(\shift,0)}]
 \foreach \i in {0,...,3}{
  \foreach \j in {0,...,3}{
   \ifnum\side=0
    \pgfmathtruncatemacro{\tint}{16+14*\i}
    \fill[rose!\tint] (\j,-\i) rectangle +(0.95,-0.95);
   \else
    \pgfmathtruncatemacro{\tint}{16+14*\j}
    \fill[teal!\tint] (\j,-\i) rectangle +(0.95,-0.95);
   \fi
  }
  \ifnum\side=0
   \node[left,rose] at (-.08,-\i-.48) {$q_{\the\numexpr\i+1\relax}$};
  \else
   \node[above,teal] at (\i+.47,.02) {$p_{\the\numexpr\i+1\relax}$};
  \fi
 }
 \end{scope}
}
\node[navy] at (7,-1.95) {$\displaystyle\sum q_i=\sum p_j$};
\node[rose] at (2,-4.55) {Negative rows};
\node[teal] at (12,-4.55) {Positive columns};
\end{tikzpicture}
\caption{A four-edge uses sixteen coordinates. Each cell is selected once by the four negative points together and once by the four positive points together.}
\label{fig:four}
\end{figure}

\begin{lemma}\label{lem:fit}
If $\Phi$ is unsatisfiable, $S_0$ has no width-two fit.
\end{lemma}
\begin{proof}
For every negative output weight, complement the corresponding hidden bit, negate its hidden score, and absorb the constant into the output threshold. All output weights are now nonnegative. Extending the threshold rule to unseen patterns, with a fixed rule at zero, gives a monotone function on two bits. Both labels occur, so it is a projection, OR or AND.

For OR, choose an accepting unit for each of the three auxiliary positive points. Two share a unit, which must also reject both negative points of their pair. This contradicts equality of the sums of its affine scores on the two pairs. The same argument using the relevant unit rules out a projection. For AND, colour each main vertex by a unit rejecting its point $q_u$. If an edge were monochromatic, one unit would reject all its $q_u$ and accept every $p_{E,j}$. This violates \eqref{eq:centroid}. The colouring would therefore satisfy $\Phi$.
\end{proof}

\step{Evaluating the constraints}
For a main vertex $u$ let $c_u$ be its designated colour and $\bar c_u$ its complementary literal or constant. In every coordinate of its block use weights $(2c_u,2\bar c_u)$ for the two units. In each auxiliary block give them weight vectors $(2,0,0,0)$ and $(0,0,2,0)$ respectively. Take both hidden thresholds equal to one and use output weights $(2,2)$ and threshold three. Assign $y$ as in Table~\ref{tab:slack}. For a four-edge, $K$ is the sum of its three non-anchor colours, the Hamming distance to its forbidden assignment. Every $T_x$ and every Boolean equation becomes zero.
\begin{table}[ht]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Sample point & $(y_{1,x},y_{2,x})$ & $B_{1,x}$ & $B_{2,x}$\\
\midrule
Main block & $(c_u,\bar c_u)$ & $6c_u$ & $6\bar c_u$\\
Main pair & $(1,1)$ & $2$ & $2$\\
Main four-edge & $(1,1)$ & $2(K-1)$ & $2(3-K)$\\
Auxiliary block & $(1,1)$ & $0$ & $0$\\
Auxiliary first halves & $(1,0)$ & $2$ & $0$\\
Auxiliary last halves & $(0,1)$ & $0$ & $2$\\
\bottomrule
\end{tabular}
\caption{Substituted slacks on the entire Boolean cube, including assignments that violate parity.}\label{tab:slack}
\end{table}

On a legal triple the distance $K$ is one or three. Both values can be attained, and either slack can therefore be set to zero. This property will let a single random choice control very long products.

\section{A cubic parity instance and its moments}
\begin{lemma}\label{lem:gap}
For any integer $g\ge1$, two cycles of length $\ell=2048g$ can be joined by a matching so that every cut with both shores of size at least $2\ell/3$ has more than $g$ edges.
\end{lemma}
\begin{proof}
The number $B$ of sets of at most $g$ positions in one cycle is bounded by
\[
 B\,128^{2047g}\le 129^{2048g},\qquad B\le 2^{64g}.
\]
Indeed weight each subset $U$ by $128^{\ell-|U|}$ and use $129^{64}\le2^{449}$. A cyclic binary word with at most $g$ transitions is specified by its initial bit and the set of transitions. A cut of size at most $g$ is thus encoded by two words $x,y$ and a set $J$ of at most $g$ positions where $x_i\ne y_{\pi(i)}$ for the matching $\pi$. There are at most $4B^3<2^{256g}$ codes.

Write $X,Y$ for the sets of ones. A matching giving this code sends $X\triangle J$ to $Y$. If the cut is balanced, then $2\ell/3\le |X|+|Y|\le4\ell/3$ and $\big||X|-|Y|\big|\le g$, so $a=|Y|$ and $\ell-a$ are both at least $256g$. For a uniform matching, the required image has probability at most $1/\binom{\ell}{a}\le 2^{-256g}$. The last bound follows by pairing $256g$ elements of an $a$-set with distinct elements of its complement and choosing one from each pair. Summing over codes proves existence.
\end{proof}

Write $G$ for the resulting connected cubic graph. Fix $r_v=1$ at one vertex and zero at all others, and let $\chi_v=(-1)^{r_v}$. For bits $z_e$ on the edges put $Y_F=\prod_{e\in F}(-1)^{z_e}$. We impose the parity equations $Y_{\delta v}=\chi_v$. They cannot all hold since their product would be $1=-1$. The following moment construction is in the spirit of parity lower bounds \cite{Gri}.
\begin{lemma}[Cut moments]\label{lem:cut}
Let $H$ be connected on $h>3$ vertices with charges in $\{-1,1\}$. Suppose every cut with both shores of size at least $h/3$ has more than $2d$ edges. On Boolean functions of degree at most $2d$ there is a linear functional $\mathcal L$ with $\mathcal L(1)=1$ and $\mathcal L(P^2)\ge0$ for $\deg P\le d$. For every vertex $u$,
\begin{equation}\label{eq:shift}
 \mathcal L(A Y_{\delta_H u})=\chi_u\mathcal L(A)
 \qquad \text{if }\deg A+|\delta_H u|\le2d.
\end{equation}
\end{lemma}
\begin{proof}
The characters $Y_F$, $|F|\le2d$, are a basis since the change between signs and bits is affine and invertible. For a noncut $F$ put $\mathcal L(Y_F)=0$. For a cut, take its unique shore $U$ of size less than $h/3$ and put $\mathcal L(Y_F)=\prod_{u\in U}\chi_u$. Such a shore exists by hypothesis, and uniqueness follows from connectivity. The empty shore gives normalization.

Index the moment matrix by edge sets of size at most $d$. Sets $F,F'$ lie in the same class when $F\triangle F'$ is a cut. This is an equivalence relation since cuts add by symmetric difference. The entry $\mathcal L(Y_{F\triangle F'})$ is zero across classes. In one class take any three indices. The three corresponding small shores have symmetric difference with empty boundary. Their union has size strictly below $h$, so that symmetric difference must be empty. The three matrix entries thus multiply to one. Fixing one index shows the block is the outer product of its column with itself. This proves positivity over the reals.

For \eqref{eq:shift} it suffices to test characters. Adding a star to a noncut leaves a noncut. For a cut with small shore $U$, the new shore $U\triangle\{u\}$ has size below $h/3+1<2h/3$. Since the new cut has at most $2d$ edges, this shore is small. Its charge product is the old one times $\chi_u$.
\end{proof}
\begin{lemma}[Local multipliers]\label{lem:local}
Take $R\ge3$, $g=4R$, and use Lemma~\ref{lem:cut} with $d=2R$. Let $P$ have Fourier degree at most $R$. Let $f$ depend on a fixed set $T$ of at most $R$ edges. Whenever $f$ is negative, suppose $T$ contains a full star on which the assignment violates parity. Then $\mathcal L(P^2 f)\ge0$.
\end{lemma}
\begin{proof}
Partition the cube by the assignments $a$ on $T$, with indicators $I_a$. On a cell with $f(a)\ge0$ use $P^2I_a=(PI_a)^2$ and $\deg(PI_a)\le2R$. On a negative cell take a violated star $\delta v\subseteq T$. We have $\deg(P^2 I_a)+3\le3R+3\le4R$, so \eqref{eq:shift} applies. Multiplying by $Y_{\delta v}$ scales the moment by $\chi_v$, while on the cell the value is $-\chi_v$. Thus $\mathcal L(P^2 I_a)=0$. Summing gives the result.
\end{proof}

\section{Splitting the edge bits}
For each $z_e$ introduce two bits $x_e^0,x_e^1$. At each vertex $v$ order the incident edges $i,j,l$ and add private bits $h_v^0,h_v^1,b_v$. Replace the parity equation at $v$ by four equations, two per $a\in\{0,1\}$,
\[
 x_i^a\oplus x_j^a\oplus h_v^a=0,\qquad
 x_l^a\oplus h_v^a\oplus b_v=a r_v .
\]
Adding all four gives the old equation at $v$ with $z_e=x_e^0\oplus x_e^1$. Hence the new instance $\Phi$ is unsatisfiable. Its $12\ell$ variables and $8\ell$ equations give $D_0=96\ell+16$ and $N_0=176\ell+10$ in \eqref{eq:counts}. The unordered triples are distinct by their private bits and the two different types of equations.

\step{Substitution}
Use independent uniform pairs $(\tau_e,u_e)\in\{0,1\}^2$ as a seed. For any assignment $z$ put
\[
 x_e^{\tau_e}=u_e,\qquad x_e^{1-\tau_e}=u_e\oplus z_e,\qquad
 h_v^a=x_i^a\oplus x_j^a,\qquad
 b_v=x_l^{\tau_i}\oplus h_v^{\tau_i}\oplus\tau_i r_v .
\]
A legal base star makes all four equations hold. Moreover, for either equation at any fixed $a$, every legal assignment of its triple can be enforced independently of $z$. Set $\tau_i=\tau_j=\tau_l=a$. The first equation allows free choices of $x_i^a,x_j^a$. For the second, one may freely choose $x_l^a$ and $h_v^a$ using $u_l$ and $u_i\oplus u_j$. This also allows either value of each individual bit to be forced.

After the substitution in Table~\ref{tab:slack}, each network variable is constant or has an associated base vertex such that it depends only on the seeds and bits on its star. In the latter case some seed on that star forces the variable identically to zero. Each inequality slack is a nonnegative constant or has both properties just given, and is nonnegative whenever its associated star satisfies parity. For the four-edge slacks use the two legal distances $1,3$. The real polynomial identity \eqref{eq:ps} holds at every substituted assignment. The equation terms vanish pointwise.

\begin{lemma}[One seed for a whole proof]\label{lem:mask}
Set $R=1152k$ for $k\ge1$. If $D_{\rm ref}\le k$ or $2M<2^k$, there is a seed such that each substituted root has Fourier degree at most $R$, and each corresponding product of slacks satisfies the hypothesis on $f$ in Lemma~\ref{lem:local}.
\end{lemma}
\begin{proof}
Make one item for every root monomial and one copy of its square's entire slack product per monomial, giving $2M$ items. An item is a product of factors. Count the distinct associated vertices among its nonconstant factors. With fewer than $384k$ vertices it depends on at most $1152k$ edges. For a slack product, a negative value forces a violated star entirely in this union. This settles the case of degree at most $k$ directly.

For an item with at least $384k$ associated vertices, select $64k$ edge-disjoint stars greedily. At each step at most six candidate vertices are removed since a star uses three edges with at most two endpoints each. On each selected star a prescribed seed makes one factor zero for all $z$. Avoiding all these prescriptions has probability at most
\[
 (64/65)^{64k}\le2^{-k}.
\]
Indeed, overwriting one star by the prescribed pattern preserves avoidance on disjoint stars and changes the pattern on this star. Recording the old pattern gives an injection from seeds avoiding all prescriptions into the seeds avoiding the remaining ones but meeting the current prescription, times a set of size at most $4^3$. This gives the factor $64/65$ by counting. Finally $(1+1/64)^{64}\ge2$.

If $2M<2^k$, some seed therefore makes every such item identically zero. A root is a sum of monomials each depending on at most $R$ edges, so its Fourier degree is at most $R$ even if the union of the supports is large. A surviving slack product has the required property for its whole support. A zero product can use the empty support.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use $k=\lfloor v/C\rfloor$, $R=1152k$, $g=4R$ and $\ell=2048g$. Then $8\ell=Ck$. Add $v-8\ell$ disjoint blocks of twelve new coordinates each. Each block supports 22 new negative examples. In zero-based notation their supports are
\[
 \{0,1,2+\lfloor j/5\rfloor,7+(j\bmod 5)\},\qquad 0\le j<22.
\]
Extend all other examples by zero. A fit would restrict to the original infeasible sample. Extend the substitution by giving the two hidden units weights $2,0$ respectively on new coordinates and hidden bits $1,0$ on new examples. These give constant nonnegative slacks. The dimension and count now have the asserted values.

If either smallness condition in Lemma~\ref{lem:mask} held, substitute the resulting seed and apply $\mathcal L$ to the identity. Lemma~\ref{lem:local} makes every square times its product nonnegative in expectation, contradicting $\mathcal L(-1)=-1$. Thus $D_{\rm ref}>k$ and $2M\ge2^k$. Lemma~\ref{lem:upper} supplies the upper bounds.
\end{proof}

\section{More than two hidden units}\label{sec:layers}
\begin{proof}[Proof of Theorem~\ref{thm:width}]
Take $k=B+1$, $v=Ck$, and use Theorem~\ref{thm:main} when $s=2$. For $s=m+2$ with $m\ge1$ denote the base count and dimension by $N_0=22v+10$ and $D_0=12v+16$.

\step{Directions}
Consider $u(t)=(1,t,\ldots,t^{D_0})$ for $t=2,\ldots,3D_0+2$. Write $u(t)=(p,Q)$, so $1\le Q$ and $\sum p_j\le Q$. Given three vectors $a_i$ of infinity norm one, the product $\prod_i(a_i\cdot u(t))$ is a nonzero polynomial of degree at most $3D_0$. At least one of our arguments is not a root. On the compact set of normalized triples the continuous function $\max_t\min_i |a_i\cdot u(t)|$ has a positive minimum. Take $\delta$ equal to half that minimum and an integer $L\ge1$ with $L\delta>192s^2$.

\step{Layers}
Use points $(u,j,j^2)$. On test layers $1\le j\le 2m+1$ take $u=(x,0)$ for all base points $x$, preserving their labels. On the next $2m$ layers take all $u=Lu(t)$, labelling the layers alternately positive and negative, starting with positive. The linear functional $2j_0 j-j^2$ selects any desired layer $j_0$. Within a layer the Boolean points are exposed, and the probes are exposed using $2t_0t-t^2$. A sufficiently small multiple of the inner exposing functional breaks the tie on the desired layer while preserving strict separation from all others. All coordinates are nonnegative integers and
\[
 D=D_0+3,\qquad N=(2m+1)N_0+2m(3D_0+1).
\]
These formulas imply $B<N\le9\cdot10^9s(B+1)$. The same construction and formulas hold for general $v\ge C$ with $k=\lfloor v/C\rfloor$ and the padding in Theorem~\ref{thm:main}.

\step{No fit}
On each test layer at least three units must vary across its points. Otherwise absorbing constant outputs into the threshold gives a width-two fit. At least three distinct units must each vary on three or more test layers, since $2(2m+1)+2m<3(2m+1)$. For each such unit write its score as $a\cdot u+b(j)$ with $b$ quadratic or lower. Variation permits normalization to $\|a\|_\infty=1$. At three distinct test indices $|b(j)|\le4$ by the weight-four property. Lagrange interpolation at these indices bounds $|b(j)|\le3\cdot4(4s)^2=192s^2$ throughout. At a common probe $Lu(t)$ chosen for these three units, their signs are fixed on every calibration layer. The remaining $s-3$ quadratic scores change sign at most twice each. Adjacent opposite labels require a hidden change, but $2m-1>2(s-3)$. This is impossible.

\step{Substituting into wider networks}
Copy both old units on test layers. Give their new probe coordinate coefficients $4,-4$ respectively and their two layer coefficients zero. On calibration layers prescribe bits $1,0$. Add one unit for each positive calibration layer $j_0$, with score $1-2(j-j_0)^2$ and bit $\ind_{\{j=j_0\}}$. Give all units output weight two and keep threshold three. Top slacks vanish and the additional units have constant nonnegative bottom slacks. Every substituted variable is constant or a copy of an old variable. The two old calibration slacks at $Lu(t)$ are
\[
 (4LQ-2)+\sum_j Lp_j w_{1j},\qquad
 \left(4LQ-2L\sum_j p_j\right)+\sum_j Lp_j(2-w_{2j}).
\]
Since $0\le w_{ij}\le2$, each is a sum of nonnegative functions on at most three base bits apiece.

For small degree, every root monomial depends on at most $3k$ bits. For small size, $M<2^B$ implies $2M<2^k$, so use the seed argument of Lemma~\ref{lem:mask} just for root monomials. In either case the roots have Fourier degree at most $1152k$. Each slack product has length at most $k$, by degree in the first case and by hypothesis in the second. Distribute it over the displayed sums. Each resulting product depends on at most $3k$ bits, and a negative value requires a violated star among those bits. Lemma~\ref{lem:local} applies term by term. The number of terms in this distribution is irrelevant because the seed has already been fixed. Again the identity yields a contradiction.
\end{proof}

\section{The singleton distribution}\label{sec:cover}

We now prove Theorem~\ref{thm:universal} without a hard family. Werby's distribution \cite{Werby} makes a top slack negative at every point missed by the sampled units. Products of slacks can therefore change sign. The argument below uses a positive leading coefficient after averaging.

For a finite nonempty alphabet $S$, write $V_k(S^s)$ for sums of functions each depending on at most $k$ of the $s$ slots. A word covers a list of letters if each requested letter occurs at least once. Repetitions impose no further condition.

\begin{lemma}[Coverage]\label{lem:coverage}
Let a list have length $h$ and $k+h\le s$. If $F\in V_k(S^s)$ vanishes on all words covering the list, then $F=0$.
\end{lemma}
\begin{proof}
A covering word exists because $h\le s$. This settles $k=0$. For $k>0$ choose any slot and take the difference of the two sections obtained by fixing two possible letters there. Terms independent of that slot cancel, so the difference belongs to $V_{k-1}(S^{s-1})$. It vanishes whenever the remaining slots cover the list. Induction makes the difference identically zero. Consequently $F$ is independent of every slot and is zero on a covering word.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universal}]
For each $u\in S$, fix an affine score at least $2$ at $u$ and at most $-2$ elsewhere on $S$. Use strict separation of $u$ from the convex hull of the other points, or a constant for a singleton. Draw $U_1,\ldots,U_s$ independently and uniformly from $S$. Give hidden unit $i$ the score for $U_i$ and substitute
\[
 y_{i,x}=\ind_{\{U_i=x\}},\qquad
 v_i=\lambda\epsilon_{U_i},\qquad \theta=0,
\]
where $\lambda$ is an indeterminate. Boolean equations hold identically and all bottom slacks are positive and independent of $\lambda$. The top slacks become
\[
 T_x=\lambda m_x-1,\qquad m_x=\sum_i \ind_{\{U_i=x\}} .
\]

Suppose a refutation has degree below $2s+2$. A term with root of degree $k$ and $h$ top factors becomes
\[
 P(U,\lambda)^2\,g(U)\prod_{j=1}^h(\lambda m_{x_j}-1),
 \qquad g>0,\quad k+h\le s.
\]
Each coefficient of $P$ lies in $V_k(S^s)$ since every substituted variable depends on at most one slot and is affine in $\lambda$. Discard identically zero roots. Let $F$ be the highest nonzero coefficient of $P$, at degree $r$. The coefficient of $\lambda^{2r+h}$ in the expected term is
\[
 \E\!\left[g F^2\prod_{j=1}^h m_{x_j}\right]>0 .
\]
Indeed, the integrand is nonnegative, and Lemma~\ref{lem:coverage} gives a covering word with $F\ne0$. All words have positive probability. In the finite sum, the highest surviving coefficients cannot cancel. Even if this degree is zero, the sum cannot equal $-1$. An empty sum also fails.
\end{proof}
\section{Formal statements and scope}
The Lean source files, dependency manifest, axiom audit and kernel replay logs accompany this preprint in the Zenodo record \archivedoi.

The formal development uses Lean 4.26.0 and mathlib v4.26.0. The input is a finite indexed sample, and convex position means that each point lies outside the convex hull over $\R$ of all other indexed points. The certificate is an equality in a real multivariate polynomial ring. The table lists entry points in the namespace \texttt{Werby}.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean name\\
\midrule
Theorem~\ref{thm:main}, including counts & \texttt{hard\_samples}\\
Theorem~\ref{thm:width} & \texttt{all\_widths}\\
Integer sample with exact layer counts & \texttt{Wide.grid\_family}\\
No eventual bound as a function of width & \texttt{no\_width\_only\_bound}\\
Theorem~\ref{thm:universal} & \texttt{question3}\\
Lemma~\ref{lem:upper} and soundness & \texttt{upper\_full\_degree}, \texttt{Polynomial.Refutation.not\_fit}\\
Actual degrees of grouped terms & \texttt{grouped\_answers}, \texttt{grouped\_question3}\\
\bottomrule
\end{tabular}
\end{center}

The size lower bounds leave the Boolean equation multipliers and inequality products free. They concern static certificates and the stated expanded-root representation. The integer construction uses a compactness argument for its scaling factor without a polynomial height bound. The universal theorem treats the original margin system. Further norm or separation constraints are outside its statement. The verification scripts build the proof from source and replay the project declarations in the Lean kernel with external dependencies imported.

\subsection*{Checking the formalization}
In the \texttt{Lean} directory, run the following with the pinned toolchain and the dependencies from \texttt{lake-manifest.json}.
\begin{verbatim}
lake exe cache get
lake build
lake env lean -DwarningAsError=true Audit.lean
lake env lean -DwarningAsError=true --run KernelReplay.lean
\end{verbatim}
The last command loads the external modules, then reads the local modules as data and replays the declarations through the kernel. The reference run covered 55 project modules including the root import, with 2,428 declaration records. This count includes 11 compiler-generated recursion helpers and 12 copies of repeated theorems. The transitive axiom check accepts only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The replay covers the local theorem library. It imports Lean and mathlib dependencies as its starting environment.

\step{Reading the statements}
Start with \texttt{Werby/Results.lean}. Its two theorems use the total degree of a collected sum of squares times its product of inequalities. The lists of roots and the list of equation multipliers are independent arguments. For the stronger width-two statement with unbounded products, use \texttt{Werby/Answers.lean} and the conversion in \texttt{Werby/Blocks.lean}. For example, \texttt{question2} gives arbitrarily large $N$ with
\[
 M\ge2^{\lfloor N/(3\,321\,888\,768)\rfloor}.
\]
Here $N$ counts individual labelled points. The dimension grows with the sample count. The exponential lower bound is measured in the number of points.

\subsection*{Use of artificial intelligence}
OpenAI's ChatGPT and Codex were used to develop the proof strategies, write the manuscript, implement the Lean formalization and run the checks described above.

\end{document}